\documentclass[12pt]{article}
\usepackage[letterpaper,textwidth=5.84in,textheight=8.12in,top=1.38in,headheight=16pt,headsep=22pt,footskip=32pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,xcolor}
\definecolor{ink}{HTML}{18314B}
\definecolor{accent}{HTML}{254C77}
\usepackage[linkcolor=accent,citecolor=accent,urlcolor=accent,colorlinks=true]{hyperref}
\hypersetup{pdftitle={Packing 13542 against deletions},pdfauthor={Jaden Wong},pdfsubject={Sharp finite counts and a worst attack at every block size}}
\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{cor}[thm]{Corollary}
\theoremstyle{definition}

\newcommand{\lead}[1]{\par\medskip\noindent\textcolor{accent}{\textbf{#1}}\enspace}

\selectfont
\begin{document}
\thispagestyle{plain}
\noindent{\color{accent}\small\scshape Permutation patterns \enspace / \enspace Study 07}\par
\vspace{.8em}
\noindent{\color{ink}\huge\bfseries Packing 13542 against deletions\par}
\vspace{.55em}
\noindent{\Large Sharp finite counts and a worst attack at every block size\par}
\vspace{.9em}
\noindent Contributed by Jaden Wong \hfill {\small MSC 2020 \enspace 05A05}\par
\vspace{.6em}
{\color{accent}\hrule height 1pt}

\begin{abstract}
How many subsequences of type 13542 can a permutation keep when an opponent removes two entries? At length eleven the answer is 12. Without deletions the maximum is 88, and against one deletion it is 42. We classify the finite tradeoff by initial count, position of the maximum and number of descents. We give an explicit optimal host, its full array of two-entry losses, and a block construction giving lower bounds at unbounded lengths. The finite upper bounds use exhaustive computation.
\end{abstract}

\section{An adversary who sees the permutation}

Fix $\tau=13542$. An occurrence in a permutation $p$ is an increasing sequence of five positions whose values have ranks $\tau$ in the order read. Positions need not be consecutive. For example the entries in positions 1,3,4,10,11 of the permutation $12468BA9753$ have values 1,4,6,5,3. Ranking them from smallest to largest gives $\tau$. We use $A$ for ten and $B$ for eleven when printing a permutation as a word. We count sets of positions, including different choices that leave the same relative order.

Write $C(p)$ for the number of occurrences. For $D$ a set of positions, write $p-D$ for the remaining sequence standardized by replacing each value with its rank. Define
\[
 R_j(p)=\min_{|D|=j} C(p-D),\qquad
 M_j(n)=\max_{p\in S_n} R_j(p).
\]
Here $0\le j\le n$, and a sequence of fewer than five entries has score zero. The order of play matters. The host chooses one permutation, and the adversary sees it before choosing the deletions. Every surviving occurrence was present originally. Thus allowing at most $j$ deletions gives the same answer.

\begin{thm}\label{finite}
For pattern $13542$ at length eleven,
\[
       (M_0,M_1,M_2)=(88,42,12).
\]
Exactly 12 permutations attain $M_2$. Among these the greatest initial count is 88. It is attained by $12468BA9753$.
\end{thm}

The initial maximum and the two-deletion maximum are compatible here. Of the 2 initial maximizers, 2 also attain the best guarantee against two deletions. The distinction between choosing a favorable maximizer and choosing arbitrarily can be read from these multiplicities.

\lead{Background}
The ordinary extremal question is the packing problem of \href{https://doi.org/10.37236/1622}{Albert, Atkinson, Handley, Holton and Stromquist}. \href{https://arxiv.org/abs/math/0409244}{Burstein and H\"ast\"o} study packing for sets of patterns. Counting distinct long patterns after deletion, as in \href{https://arxiv.org/abs/1211.7117}{Homberger}, retains different information from counting surviving occurrences of one specified pattern. The random-host perspective of \href{https://arxiv.org/abs/1312.3955}{Janson, Nakamura and Zeilberger} is useful for checks on averages. Here the deletions are chosen against the host.

Study 7 of 20. This standalone edition reproduces the $13542$ case of Jaden Wong's \emph{Packing against deletions}, Hexagon submission 2612.11888v1. The results appear in that collection. This edition includes the common proofs and code so the case can be read and checked separately.

\section{Symmetry and local structure}

Reversing the position order, complementing every value and inverting a permutation all act by symmetries of its plot. Each takes selected points to selected points and deletion sets to deletion sets. Applying the same operation to the target therefore preserves the full unconstrained optimization problem, including the number of optimal hosts. The distinct patterns covered by this calculation are
\[
 13542,\quad 15243,\quad 24531,\quad 32415,\quad 34251,\quad 42135,\quad 51423,\quad 53124 .
\]
For inversion, deleting a position in the original plot means deleting the corresponding value position after reflection. This bijection depends on the host. A condition on the position of the maximum need not be preserved by this correspondence.

\lead{Intervals of the target}
A contiguous interval of positions with consecutive ranks is a possible block of an occurrence lying within a single inflated entry. For a monotone block the consecutive ranks must also be monotone. In $13542$ the maximal monotone runs with consecutive ranks, including isolated entries, are $1$, $3$, $54$, $2$. The rule is to cut at every adjacent difference of absolute value greater than one. Two successive unit differences cannot have opposite signs, since that would repeat a rank.

For example, the run $54$ can be read inside a single decreasing block. The entries outside this run must then use blocks with precisely the order relations obtained by contracting it to one rank.

The following profile records all order types of the four-entry subsequences obtained by removing a target entry. It will also identify which substitution of a two-point block can work. A deletion means omitting a specified position, even when two rows give the same answer.
\begin{center}\small\setlength{\tabcolsep}{4pt}\begin{tabular}{@{}rrr@{}}\toprule Position & Value & Four ranks left\\\midrule
1 & 1 & 2431\\
2 & 3 & 1432\\
3 & 5 & 1342\\
4 & 4 & 1342\\
5 & 2 & 1243\\\bottomrule\end{tabular}\end{center}
To lift a four-point occurrence by drawing two entries from one block, the two positions inside the block must be adjacent in the target and their ranks consecutive. Contract such a pair and standardize. The resulting four-point word must be the pattern of the four supporting blocks. Conversely these conditions suffice if the internal order agrees with the sign of the pair. This argument will extend to arbitrary block multiplicities.

\section{A certificate for the lower bound}

Consider the host $p=12468BA9753$. Its plot is shown with the indicated example occurrence highlighted.
\begin{center}\setlength{\unitlength}{1pt}\begin{picture}(240,164)\color{ink}\linethickness{0.25pt}\put(27,12){\makebox(0,0){\scriptsize 1}}\put(10,26){\makebox(0,0){\scriptsize 1}}\put(22,26){\color{black!17}\line(1,0){211}}\put(47,12){\makebox(0,0){\scriptsize 2}}\put(10,39){\makebox(0,0){\scriptsize 2}}\put(22,39){\color{black!17}\line(1,0){211}}\put(67,12){\makebox(0,0){\scriptsize 3}}\put(10,52){\makebox(0,0){\scriptsize 3}}\put(22,52){\color{black!17}\line(1,0){211}}\put(87,12){\makebox(0,0){\scriptsize 4}}\put(10,65){\makebox(0,0){\scriptsize 4}}\put(22,65){\color{black!17}\line(1,0){211}}\put(107,12){\makebox(0,0){\scriptsize 5}}\put(10,78){\makebox(0,0){\scriptsize 5}}\put(22,78){\color{black!17}\line(1,0){211}}\put(127,12){\makebox(0,0){\scriptsize 6}}\put(10,91){\makebox(0,0){\scriptsize 6}}\put(22,91){\color{black!17}\line(1,0){211}}\put(147,12){\makebox(0,0){\scriptsize 7}}\put(10,104){\makebox(0,0){\scriptsize 7}}\put(22,104){\color{black!17}\line(1,0){211}}\put(167,12){\makebox(0,0){\scriptsize 8}}\put(10,117){\makebox(0,0){\scriptsize 8}}\put(22,117){\color{black!17}\line(1,0){211}}\put(187,12){\makebox(0,0){\scriptsize 9}}\put(10,130){\makebox(0,0){\scriptsize 9}}\put(22,130){\color{black!17}\line(1,0){211}}\put(207,12){\makebox(0,0){\scriptsize 10}}\put(10,143){\makebox(0,0){\scriptsize 10}}\put(22,143){\color{black!17}\line(1,0){211}}\put(227,12){\makebox(0,0){\scriptsize 11}}\put(10,156){\makebox(0,0){\scriptsize 11}}\put(22,156){\color{black!17}\line(1,0){211}}\put(27,26){\color{accent}\circle*{8}}\put(47,39){\color{black!50}\circle*{4}}\put(67,65){\color{accent}\circle*{8}}\put(87,91){\color{accent}\circle*{8}}\put(107,117){\color{black!50}\circle*{4}}\put(127,156){\color{black!50}\circle*{4}}\put(147,143){\color{black!50}\circle*{4}}\put(167,130){\color{black!50}\circle*{4}}\put(187,104){\color{black!50}\circle*{4}}\put(207,78){\color{accent}\circle*{8}}\put(227,52){\color{accent}\circle*{8}}\end{picture}\end{center}
Let $a_i$ be the number of occurrences using position $i$, and $a_{ih}$ the number using both $i$ and $h$. Counting once for every marked position or pair gives
\[
 \sum_i a_i=5C,\qquad \sum_{i<h}a_{ih}=10C .
\]
The complete loss from erasing $i,h$ is $a_i+a_h-a_{ih}$ by inclusion and exclusion. The following table gives the input for single deletions.
\begin{center}\footnotesize\setlength{\tabcolsep}{3pt}\begin{tabular}{@{}rrrrrrrrrrrr@{}}\toprule $i$ & 1 & 2 & 3 & 4 & 5 & 6 & 7 & 8 & 9 & 10 & 11\\\midrule
$p_i$ & 1 & 2 & 4 & 6 & 8 & B & A & 9 & 7 & 5 & 3\\
$a_i$ & 36 & 36 & 39 & 40 & 36 & 41 & 41 & 41 & 42 & 42 & 46\\
Left & 52 & 52 & 49 & 48 & 52 & 47 & 47 & 47 & 46 & 46 & 42\\\bottomrule\end{tabular}\end{center}
The column of remaining counts sums to 528. The worst single deletion leaves 42 copies in this particular host. For two deletions the upper triangle below records the number remaining, with row and column indexed by the two original positions.
\begin{center}\footnotesize\setlength{\tabcolsep}{4pt}\begin{tabular}{@{}rrrrrrrrrrr@{}}\toprule $i$ & 2 & 3 & 4 & 5 & 6 & 7 & 8 & 9 & 10 & 11\\\midrule
1 & 16 & 26 & 27 & 29 & 27 & 27 & 27 & 26 & 26 & 29\\
2 &  & 26 & 27 & 29 & 27 & 27 & 27 & 26 & 26 & 29\\
3 &  &  & 18 & 24 & 23 & 23 & 23 & 24 & 29 & 29\\
4 &  &  &  & 20 & 24 & 24 & 24 & 29 & 29 & 18\\
5 &  &  &  &  & 29 & 29 & 29 & 29 & 24 & 18\\
6 &  &  &  &  &  & 22 & 22 & 20 & 22 & 19\\
7 &  &  &  &  &  &  & 22 & 20 & 22 & 19\\
8 &  &  &  &  &  &  &  & 20 & 22 & 19\\
9 &  &  &  &  &  &  &  &  & 18 & 18\\
10 &  &  &  &  &  &  &  &  &  & 12\\\bottomrule\end{tabular}\end{center}
The least entry is 12, attained by one pair. For example deleting positions 10 and 11 kills 42 and 46 copies respectively, with 12 counted in both lists. Thus
\[
                88-42-46+12=12 .
\]
The pair array has sum 1320. One may check it without finding intersections by counting the five-point subsequences in each of the 55 nine-point cards directly. A second check is that an occurrence avoids exactly $\binom{6}{2}=15$ pairs of positions.

\lead{Variation under a uniform attack}
If the deleted pair is sampled uniformly instead, the expected surviving count is $15\cdot 88/55$. The distribution is given by the following grouped counts. Each entry has the form (survivors, number of pairs).
\begin{center}\small $(12,1)$\quad $(16,1)$\quad $(18,5)$\quad $(19,3)$\\$(20,4)$\quad $(22,6)$\quad $(23,3)$\quad $(24,6)$\\$(26,6)$\quad $(27,8)$\quad $(29,12)$\end{center}
The variance is $190/11$. This follows by weighting squared entries by the displayed multiplicities, dividing by 55 and subtracting the square of the mean. The minimum, unlike the variance, is sensitive to even one unusually destructive pair.

\section{Upper bounds by deletion}

\begin{lem}\label{ave}
For $n\ge5$ and $0\le j\le n$,
\[
       \binom nj R_j(p)\le \binom{n-5}j C(p).
\]
Equality holds exactly when every deletion set of size $j$ leaves the same count. Use zero for binomial coefficients above the upper index.
\end{lem}
\begin{proof}
Sum $C(p-D)$ over the deletion sets. Reversing the summation gives one contribution per occurrence and per choice of $j$ positions in its complement. The minimum is at most the average and agrees precisely for constant data.
\end{proof}
At length eleven this yields upper bounds $\lfloor 6\cdot 88/11\rfloor=48$ and $\lfloor15\cdot 88/55\rfloor=24$ once the ordinary maximum has been computed. The respective differences from the true optima are 6 and 12. The averaging calculation alone leaves room for a stronger guarantee than the census permits.

\begin{prop}\label{rec}
For $n>5$ the complete scoring recurrence is
\begin{align*}
 C(p)&=\frac{\sum_i C(p-\{i\})}{n-5},\\
 R_j(p)&=\min_i R_{j-1}(p-\{i\}) \quad(j=1,2).
\end{align*}
\end{prop}
\begin{proof}
Use the double count in Lemma~\ref{ave} with $j=1$ for the equality in the numerator. For the second line, first choose one deleted entry, then choose the remaining deletions in the shortened word. Every deletion set is represented, and its possible orders of removal leave the same standardized sequence. Taking successive minima gives the formula.
\end{proof}

Initialize the three scores on five points by the indicator of equality with $13542$ and two zeros. At a new length the recurrence uses only the first two scores at the preceding length. In particular there is no need to store the three scores for every length simultaneously.

\section{Finite optima and multiplicities}

The following table gives each maximum followed by its number of optimizing permutations. A zero maximum makes every permutation an optimizer.
\begin{center}\footnotesize\setlength{\tabcolsep}{4pt}\begin{tabular}{@{}rrrrrrr@{}}\toprule $n$ & $M_0$ & Number & $M_1$ & Number & $M_2$ & Number\\\midrule
5 & 1 & 1 & 0 & 120 & 0 & 120\\
6 & 3 & 1 & 0 & 720 & 0 & 720\\
7 & 7 & 1 & 1 & 1 & 0 & 5040\\
8 & 16 & 1 & 3 & 4 & 0 & 40320\\
9 & 29 & 3 & 9 & 2 & 1 & 1\\
10 & 52 & 3 & 24 & 8 & 4 & 2\\
11 & 88 & 2 & 42 & 2 & 12 & 12\\\bottomrule\end{tabular}\end{center}
For the two-deletion column the first positive order is 9. A selection of optimal hosts appears next. Ties for a deletion objective are resolved by preferring larger initial count and then lexicographically smaller words.
\begin{center}\small\setlength{\tabcolsep}{4pt}\begin{tabular}{@{}rrrr@{}}\toprule $n$ & Initial & One deletion & Two deletions\\\midrule
5 & 13542 & 13542 & 13542\\
6 & 136542 & 136542 & 136542\\
7 & 1357642 & 1357642 & 1357642\\
8 & 13587642 & 13587642 & 13587642\\
9 & 124698753 & 124698753 & 135798642\\
10 & 1246A98753 & 1256A98734 & 12468A9753\\
11 & 12468BA9753 & 12468BA9753 & 12468BA9753\\\bottomrule\end{tabular}\end{center}

\begin{proof}[Computational proof of Theorem~\ref{finite}]
At each length enumerate the permutations of the ordered alphabet in lexicographic order, beginning at the increasing permutation. The successor operation finds the last adjacent ascent, exchanges its lower endpoint with the smallest greater entry in the decreasing suffix, and reverses the remaining suffix. This advances to the least larger word and stops only at the decreasing permutation. It visits each permutation once.

To locate a shorter card in the preceding array, read the rank of each entry among the unused symbols, counting from zero. At a step with $m$ symbols left and digit $d$, replace the accumulator $z$ by $mz+d$, starting at zero. Each smaller choice skips $(m-1)!$ words, so expansion gives the zero-based lexicographic index. The omitted value is removed from the alphabet before computing the digits.

By Proposition~\ref{rec}, all entries computed in this order are correct by induction on length. Group the results by $C$, keeping a running maximum and the number attaining it separately for each deletion budget. On strict improvement reset the multiplicity to one. On equality add one. The final length has $11!=39\,916\,800$ words. The last row of the first table comes from taking the largest scores across groups and summing their multiplicities at ties. The detailed groups below give the last assertion of the theorem.
\end{proof}

The division in the first recurrence is exact. Up to length eleven an ordinary count never exceeds $\binom{11}5=462$, and the numerator never exceeds $6\cdot462=2772$. These bounds justify the unsigned 16-bit intermediate counts in the original enumeration. The running multiplicities fit signed 32-bit integers. The reference implementation uses Python integers for the arithmetic.

\section{What initial abundance buys}

For an attainable count $m$ put
\[
 b_j(m)=\max\{R_j(p):p\in S_{11},\ C(p)=m\}.
\]
A host designer might require a floor on the initial count while seeking the best insurance against deletions. For a floor $h$, the answer is the suffix maximum $\max_{m\ge h} b_j(m)$. Scanning from the largest $m$ downwards, keep only the strict records. Equal values are resolved in favor of the larger initial count. The following table lists all the records for two deletions.
\begin{center}\small\setlength{\tabcolsep}{4pt}\begin{tabular}{@{}rrrr@{}}\toprule Initial & Guaranteed & Number & Example\\\midrule
88 & 12 & 2 & 12468BA9753\\\bottomrule\end{tabular}\end{center}
For a floor $h$ use the row of smallest displayed initial count at least $h$. This works because every omitted group has a weakly better group at a larger count. In particular at the floor 88 the guarantee is 12. A higher floor is infeasible.

The next table gives the 14 largest attainable initial counts. Here $N$ counts all hosts at that initial count, $b_1,b_2$ are the two best guarantees and $N_1,N_2$ count those attaining them separately. The last column gives one maximizer of the two-deletion score within the row.
\begin{center}\footnotesize\setlength{\tabcolsep}{4pt}\begin{tabular}{@{}rrrrrrr@{}}\toprule $m$ & $N$ & $b_1$ & $N_1$ & $b_2$ & $N_2$ & Example\\\midrule
73 & 24 & 35 & 4 & 6 & 2 & 13486BA9752\\
74 & 43 & 36 & 2 & 12 & 2 & 12478BA9563\\
75 & 39 & 36 & 2 & 10 & 2 & 14268BA9753\\
76 & 35 & 40 & 8 & 12 & 6 & 12468BA9735\\
77 & 12 & 39 & 4 & 7 & 1 & 13579BA8642\\
78 & 21 & 36 & 6 & 12 & 2 & 12487BA9653\\
79 & 7 & 35 & 2 & 9 & 2 & 12648BA9753\\
80 & 24 & 40 & 8 & 6 & 9 & 12568BA9734\\
81 & 2 & 35 & 2 & 8 & 2 & 12469BA8753\\
82 & 7 & 36 & 2 & 9 & 2 & 12486BA9753\\
84 & 2 & 36 & 2 & 0 & 2 & 12467BA9853\\
86 & 6 & 36 & 6 & 0 & 6 & 12476BA9853\\
87 & 1 & 29 & 1 & 6 & 1 & 1357BA98642\\
88 & 2 & 42 & 2 & 12 & 2 & 12468BA9753\\\bottomrule\end{tabular}\end{center}
There are 87 attainable initial counts altogether, including zero. The full list in \texttt{anc/scores.tsv} permits any other floor to be checked. Multiplicities across the two objectives need not refer to the same permutations, which is why the last column specifies a host for just one of them.

\section{Two constrained optimizations}

\lead{Location of the largest entry}
Prescribe $p_i=11$ before selecting the host. This partitions the feasible set into eleven equal parts of size $10!$. The three columns of maxima refer to zero, one and two deletions. The final two columns give the number of two-deletion optimizers in the part and the first one in lexicographic order.
\begin{center}\footnotesize\setlength{\tabcolsep}{4pt}\begin{tabular}{@{}rrrrrr@{}}\toprule $i$ & $M_0$ & $M_1$ & $M_2$ & Number & Example\\\midrule
1 & 52 & 24 & 4 & 2 & B12468A9753\\
2 & 52 & 24 & 4 & 2 & 1B2468A9753\\
3 & 59 & 24 & 4 & 4 & 12B468A9753\\
4 & 73 & 24 & 5 & 2 & 148B26A9753\\
5 & 87 & 40 & 9 & 2 & 1248B6A9753\\
6 & 88 & 42 & 12 & 12 & 12468BA9735\\
7 & 74 & 32 & 8 & 8 & 124689BA753\\
8 & 62 & 24 & 4 & 21 & 12468A9B753\\
9 & 54 & 24 & 4 & 4 & 12468A97B53\\
10 & 52 & 24 & 4 & 2 & 12468A975B3\\
11 & 52 & 24 & 4 & 2 & 12468A9753B\\\bottomrule\end{tabular}\end{center}
The optimal positions for two deletions are 6. The loss from requiring the least favorable position is 8. To see the role of the target maximum, note that its position in $13542$ is 3. If an occurrence uses the host maximum, it must therefore use 2 earlier and 2 later entries. The maximum can participate in at most
\[
                 \binom{i-1}{2}\binom{11-i}{2}
\]
copies. This can rule out a large contribution from that entry, even though copies omitting it remain possible.

\lead{Descent budget}
A descent is an adjacent pair $p_i>p_{i+1}$. In the table $d$ is the exact number of descents, measured before any attack. The remaining columns have the same meaning as above.
\begin{center}\footnotesize\setlength{\tabcolsep}{4pt}\begin{tabular}{@{}rrrrrr@{}}\toprule $d$ & $M_0$ & $M_1$ & $M_2$ & Number & Example\\\midrule
0 & 0 & 0 & 0 & 1 & 123456789AB\\
1 & 0 & 0 & 0 & 2036 & 123456789BA\\
2 & 48 & 24 & 1 & 4 & 1369B47A258\\
3 & 68 & 32 & 8 & 1 & 12469BA7835\\
4 & 80 & 40 & 12 & 2 & 12468BA9735\\
5 & 88 & 42 & 12 & 5 & 12468BA9753\\
6 & 88 & 42 & 12 & 4 & 12487BA9653\\
7 & 86 & 40 & 12 & 1 & 21487BA9653\\
8 & 80 & 40 & 3 & 1 & 321975BA864\\
9 & 0 & 0 & 0 & 2036 & 1BA98765432\\
10 & 0 & 0 & 0 & 1 & BA987654321\\\bottomrule\end{tabular}\end{center}
The smallest descent budget allowing the unrestricted two-deletion score is 4. Maximizing over the rows with index at most a given budget proves this assertion. The target itself has 2 descents. Every descending comparison in a subsequence requires a descent in the corresponding gap of the host. Such gaps have disjoint edges. Applying the same observation to ascents shows that only rows with $2\le d\le 8$ can have positive initial count. These restrictions give a check on the extreme rows that does not use deletion scoring.

\section{A construction at arbitrary scale}

Take a word $q$ of length eleven and replace each entry by an interval of $m$ consecutive values. Put the intervals in the relative order of the entries of $q$ and read each interval either increasingly throughout the construction or decreasingly throughout. Denote the common sign by $\epsilon$. In particular the external order and the internal order are prescribed separately.

A template is a nondecreasing list of five block indices. For repeated indices compare entries by the internal sign, and for unequal indices compare the corresponding entries of $q$. Retain precisely the templates with order type $13542$. If $e_i$ counts the uses of block $i$ and $z_i$ positions remain in that block, define
\[
        F_{q,\epsilon}(z)=\sum_{e\text{ retained}}\prod_{i=1}^{11}
                                           \binom{z_i}{e_i}.
\]
\begin{thm}\label{block}
The best guaranteed count in this fixed construction after $j$ deletions equals
\[
 \min\left\{F_{q,\epsilon}(m\mathbf1-d):
         0\le d_i\le m,\quad d_i\in\mathbb Z,\quad\sum_i d_i=j\right\}.
\]
\end{thm}
\begin{proof}
Every subsequence has a unique nondecreasing list of block indices. Once these have been fixed, the surviving values chosen within each block have the prescribed order, so only their number matters. Choices in different blocks are independent. This proves the product, and summation over the distinct lists counts each occurrence exactly once. Every feasible vector of deletions can be realized by erasing the given numbers of positions from the corresponding blocks.
\end{proof}

For two erasures and $m\ge2$ the minimization has just $11+\binom{11}2=66$ candidates. The following table uses three base hosts chosen for the three objectives at eleven. The label $j$ specifies the column of the earlier witness table, and the sign specifies the common internal order. Equal hosts are retained when one permutation plays multiple roles.

\begin{center}\footnotesize\setlength{\tabcolsep}{3pt}\begin{tabular}{@{}rrrrrrrrrr@{}}\toprule $j$ & Sign & 11111 & 2111 & 221 & 311 & 32 & 41 & 5 & $L$\\\midrule
0 & + & 88 & 0 & 0 & 0 & 0 & 0 & 0 & 10560\\
0 & $-$ & 88 & 66 & 0 & 0 & 0 & 0 & 0 & 14520\\
1 & + & 88 & 0 & 0 & 0 & 0 & 0 & 0 & 10560\\
1 & $-$ & 88 & 66 & 0 & 0 & 0 & 0 & 0 & 14520\\
2 & + & 88 & 0 & 0 & 0 & 0 & 0 & 0 & 10560\\
2 & $-$ & 88 & 66 & 0 & 0 & 0 & 0 & 0 & 14520\\\bottomrule\end{tabular}\end{center}
A heading such as $2111$ means that the positive multiplicities, sorted decreasingly, are $2,1,1,1$. For equal untouched loads $m$ its contribution is the table entry times $\binom m2 m^3$. For unequal loads the locations of the repeated indices matter. The checker generates the templates in the order of combinations with repetition, so it retains those locations.

\lead{Selecting a base}
For each row compute
\[
        L(q,\epsilon)=\sum_{e\text{ retained}}
                                 \frac{120}{\prod_i e_i!}.
\]
This is 120 times the coefficient of $m^5$ in the untouched polynomial. The all-distinct column alone contributes $120C(q)$. Among the six rows a largest $L$ is 14520, realized by the word $12468BA9753$ with decreasing blocks. The following measurements concern this row. The columns give the untouched count, the worst counts for both deletions in the same block or in different blocks, and one pair of block indices attaining the overall minimum. Equal indices indicate two losses in the same block.
\begin{center}\footnotesize\setlength{\tabcolsep}{4pt}\begin{tabular}{@{}rrrrr@{}}\toprule $m$ & Untouched & Same & Different & Blocks\\\midrule
2 & 3344 & 1632 & 1808 & 11,11\\
3 & 26730 & 17658 & 18396 & 11,11\\
4 & 115456 & 86144 & 88224 & 11,11\\
5 & 357500 & 285000 & 289700 & 11,11\\
8 & 3829760 & 3345408 & 3372416 & 11,11\\
10 & 11770000 & 10580000 & 10642800 & 11,11\\
20 & 381920000 & 362640000 & 363477600 & 11,11\\\bottomrule\end{tabular}\end{center}

\section{A worst attack valid at every scale}

\begin{thm}
For the word $12468BA9753$ with decreasing blocks of size $m\ge2$, a worst pair of erasures always takes both entries in block 11. In particular with $z=m-2$ the exact guarantee for this host is
\[
                   \sum_{j=0}^5 b_j\binom zj,\qquad
\]
where the six coefficients in order are
\[
                 (1632,16026,52460,77910,54360,14520).
\]
\end{thm}
\begin{proof}
After fixing the two blocks hit by the attack, every term of the template sum is a product of binomial polynomials of total degree five. For its sum $f$ form the forward differences $\Delta f(m)=f(m+1)-f(m)$. The six numbers $\Delta^j f(2)$ determine $f$ since the basis $\binom{m-2}j$ has unit diagonal on evaluation at $m=2,\ldots,7$, and forward difference lowers the bottom index by one. Thus comparison coefficient by coefficient in this basis suffices for comparison at every integer $m\ge2$.

There are 36 different polynomials among the 66 attacks. The table gives one representative pair per polynomial, the number $N$ of pairs yielding it, and the differences of its first five coefficients from the claimed minimum. All leading coefficients agree because subtracting fixed block losses leaves the leading term unchanged. The multiplicities sum to 66.
\begin{center}\footnotesize\setlength{\tabcolsep}{4pt}\begin{tabular}{@{}rrrrrrr@{}}\toprule Blocks & $N$ & $d_0$ & $d_1$ & $d_2$ & $d_3$ & $d_4$\\\midrule
11,11 & 1 & 0 & 0 & 0 & 0 & 0\\
6,11 & 3 & 240 & 705 & 878 & 486 & 96\\
5,11 & 1 & 240 & 723 & 922 & 525 & 108\\
10,11 & 1 & 176 & 562 & 780 & 498 & 120\\
4,11 & 1 & 244 & 746 & 968 & 564 & 120\\
9,11 & 1 & 240 & 750 & 1012 & 624 & 144\\
6,6 & 6 & 272 & 862 & 1204 & 780 & 192\\
5,6 & 3 & 368 & 1144 & 1520 & 915 & 204\\
5,5 & 1 & 288 & 927 & 1314 & 864 & 216\\
6,10 & 3 & 304 & 992 & 1392 & 894 & 216\\
4,6 & 3 & 320 & 1030 & 1428 & 906 & 216\\
4,5 & 1 & 294 & 984 & 1410 & 924 & 228\\
5,10 & 1 & 330 & 1074 & 1498 & 954 & 228\\
3,11 & 1 & 368 & 1162 & 1580 & 981 & 228\\
10,10 & 1 & 160 & 650 & 1100 & 840 & 240\\
4,4 & 1 & 192 & 726 & 1172 & 864 & 240\\
6,9 & 3 & 288 & 972 & 1416 & 948 & 240\\
4,10 & 1 & 374 & 1192 & 1634 & 1023 & 240\\\bottomrule\end{tabular}\end{center}\begin{center}\footnotesize\setlength{\tabcolsep}{4pt}\begin{tabular}{@{}rrrrrrr@{}}\toprule Blocks & $N$ & $d_0$ & $d_1$ & $d_2$ & $d_3$ & $d_4$\\\midrule
5,9 & 1 & 372 & 1194 & 1656 & 1053 & 252\\
9,10 & 1 & 276 & 966 & 1456 & 1008 & 264\\
4,9 & 1 & 378 & 1224 & 1710 & 1095 & 264\\
9,9 & 1 & 216 & 837 & 1374 & 1026 & 288\\
1,11 & 2 & 390 & 1284 & 1818 & 1179 & 288\\
3,6 & 3 & 344 & 1204 & 1808 & 1245 & 324\\
3,5 & 1 & 360 & 1260 & 1888 & 1296 & 336\\
3,4 & 1 & 310 & 1148 & 1802 & 1290 & 348\\
3,10 & 1 & 404 & 1378 & 2024 & 1365 & 348\\
3,9 & 1 & 366 & 1308 & 2002 & 1404 & 372\\
1,6 & 6 & 400 & 1409 & 2126 & 1470 & 384\\
1,5 & 2 & 426 & 1491 & 2232 & 1530 & 396\\
1,10 & 2 & 396 & 1422 & 2184 & 1536 & 408\\
1,4 & 2 & 408 & 1455 & 2218 & 1548 & 408\\
1,9 & 2 & 402 & 1461 & 2268 & 1611 & 432\\
3,3 & 1 & 264 & 1140 & 2000 & 1566 & 456\\
1,3 & 2 & 426 & 1608 & 2574 & 1878 & 516\\
1,1 & 3 & 352 & 1484 & 2568 & 1992 & 576\\\bottomrule\end{tabular}\end{center}
All differences are nonnegative. The zero row is attained at the asserted block, proving the formula. To reproduce the finite comparison, loop through all $i\le j$ in $[1,11]$, decrement these two block loads with repetition, and evaluate the template sum for the six successive sizes. Subtract adjacent values repeatedly, recording the first value at each level. The file \texttt{anc/scales.py} performs precisely this calculation. The conclusion concerns the stated block construction. It supplies a lower bound for the unrestricted maximum.
\end{proof}

\section{Density after a small fraction of erasures}

Write $\delta_\tau$ for the limiting ordinary packing density. For completeness, if $5\le h\le n$, choose an $h$-point subsequence uniformly in an ordinary maximizing host. Each occurrence survives with probability $\binom h5/\binom n5$. Consequently
\[
      \frac{M_0(n)}{\binom n5}\le\frac{M_0(h)}{\binom h5}.
\]
The bounded nonincreasing ratio has a limit. The calculation at eleven gives an upper bound on this limit.

\begin{cor}
If $j(n)$ is a nonnegative integer with $j(n)=o(n)$, then
\[
 \lim_{n\to\infty}\frac{M_{j(n)}(n)}{\binom n5}
           =\delta_\tau,\qquad
       120/1331\le\delta_\tau\le 4/21 .
\]
\end{cor}
\begin{proof}
A deleted entry destroys at most $\binom{n-1}4$ original occurrences. Using an ordinary maximizing host gives a loss of at most $5j(n)/n$ after normalization. The ordinary maximum is also an upper bound, proving convergence. For the lower bound specialize Theorem~\ref{block} to no deletions. The leading term of the best displayed construction is $14520 m^5/120$, whereas $\binom{11m}5$ has leading term $11^5m^5/120$. Take the subsequence of lengths $11m$. The upper endpoint is $88/\binom{11}5$.
\end{proof}
These are bounds from the displayed constructions and the finite census. No assertion is made that the interval improves the best known bounds for the ordinary density.

\lead{A quantitative extension}
If $j\le m$, every block retains at least $m-j$ positions. By monotonicity of the binomial products the answer is at least the untouched count for block size $m-j$. For $j=\lfloor\alpha m\rfloor$ with $0\le\alpha\le1$ the lower limit, normalized by $\binom{11m}5$, is therefore at least $(120/1331)(1-\alpha)^5$. This comparison pays for the worst depletion in every block simultaneously. The finite minimization above uses the shared budget and can be much sharper.

\section{Checks and reproducibility}

Two global identities check each length in the enumeration. The number of words across count classes must be $n!$. The total number of occurrences across all words must be $n!\binom n5/120$, since each five-position choice displays each of the 120 rank orders equally often. At length eleven the second sum is 153679680. Both checks are enforced at each length.

The file \texttt{anc/scores.tsv} has one row per group. Its first fields are the target, host size, grouping letter and key. For F the key is initial count. It is followed by the group size and two triples (best score, multiplicity, first witness), for budgets one and two. For D and P the keys are descent count and zero-based maximum position. Each is followed by three triples, starting at budget zero.

The original census evaluated all twenty targets together using a C++ implementation of Proposition~\ref{rec}. The independent Python implementation \texttt{anc/recount.py} reproduces the rows for this target alone. Run it with an argument of 11 for the full enumeration. Its default cap is eight, since the pure Python full run is expensive. The two implementations were compared through eight. The additional checker \texttt{anc/check.py} tests all the supplied winning examples directly by subsequences, verifies the two global identities and checks all initial-count groups through eight by direct enumeration. It also checks the inflated counts at block size two by a direct search on 22 entries.

The Lean 4.19.0 file was run twice with trust level zero and warnings treated as errors. It derives the two integer upper bounds from their incidence inequalities and proves the subtraction identity used in the loss table. For $12468BA9753$ it checks all 55 supplied triples $(a_i,a_h,a_{ih})$ against the claimed minimum, verifying both the lower bound and attainment in that table. The construction of the triples from the permutation, the census, and the general combinatorial proofs are outside Lean. The upper bounds in Theorem~\ref{finite} rely on the exhaustive calculation.

\lead{Provenance}
Jaden Wong directed the project. OpenAI Codex prepared the research, manuscript, formal lemmas and computations. No human mathematical review is claimed.
\end{document}